\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage[letterpaper,top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{tikz,booktabs,needspace}
\usepackage[backend=biber,style=alphabetic,sorting=nyt,maxnames=99,giveninits=true,doi=true,url=false,isbn=false,eprint=true]{biblatex}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdfauthor={Zhenyu Sun},pdftitle={Branch lifetimes at folds of stochastic differential-algebraic equations}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{assumption}[theorem]{Assumption}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Nt}{\widetilde N}
\newcommand{\Ac}{\mathcal A^{\mathrm c}}
\newcommand{\Ak}{\mathcal A^{\dagger}}
\newcommand{\J}{\mathsf J}
\newcommand{\Ct}{\mathsf C}
\newcommand{\sph}{\mathbb S^{m-1}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\loc}{\mathcal D}
\newcommand{\Vop}{\mathcal V}
\newcommand{\barT}{\overline\tau}
\newcommand{\lawc}{\mathbb P^{\mathrm c}}
\newcommand{\Ec}{\mathbb E^{\mathrm c}}
\newcommand{\zero}{\delta_{\partial}}
\title{Branch lifetimes at folds of stochastic differential-algebraic equations}
\author{Zhenyu Sun}
\affil{School of Mathematics and Statistics\\Northeastern University at Qinhuangdao, China}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We study the loss of a regular branch of a stochastic differential-algebraic equation at a fold. The differential variables receive symmetric stable impulses of index $\alpha\in(0,2)$ tangent to a uniformly convex graph. Each impulse decreases the height $h$ above the graph by the remainder after linearization. The resulting jump kernel has order $\alpha/2$, while the continuous normal motion has variance rate $4\sigma^2 h$ and drift $\delta\sigma^2$. The coefficients may depend on both the tangential state and the algebraic variable.

Continuous contact occurs only where the boundary value of $\delta$ is less than two. When the impulse directions span the tangential space, every open set meeting this region receives positive contact probability. For stable forcing at all mark sizes the negative logarithm of the survival probability has order $T^{1-\alpha/2}$ at large times. As the initial height tends to zero the probability of jump exit changes order at the boundary value $\delta=\alpha$, with a logarithmic factor at equality. At continuous contact the inverse algebraic Jacobian is locally integrable in time to every positive power below two, with divergence at two. For a family of quadratic folds we prove joint convergence of the simulated lifetime and cause of termination.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}
Consider a differential-algebraic equation with two differential variables $U,V$ and one algebraic variable $Y$, constrained by
\begin{equation*}
 Y^2+\kappa V^2=U,\qquad Y>0,\qquad \kappa>0\,.
\end{equation*}
The branch can be followed as long as $H=U-\kappa V^2$ stays positive. If $H$ reaches zero continuously, the two real roots merge and the derivative of the positive root becomes singular. An impulse can end the branch at a strictly positive pre-jump height. For example, a displacement $(\Delta U,\Delta V)=(2\kappa Vz,z)$ lies in the tangent line to the current level curve of $H$, yet
\begin{equation*}
 (U+2\kappa Vz)-\kappa(V+z)^2=H-\kappa z^2\,.
\end{equation*}
A mark of size at least $\sqrt{H/\kappa}$ removes the state from the open domain of the chosen branch. The smaller marks contribute a cumulative loss even on paths with no jump exit.

Where can continuous contact occur in the presence of infinitely many impulses, and how long can a regular branch survive their cumulative effect? We address both for systems with a simple fold, stable tangential forcing and square-root normal diffusion. The tangential state may have several components. The drift, diffusion and impulse amplitudes may depend on the reconstructed root. In particular the height need not be a Markov process in its own right.

\paragraph{Two thresholds.}
Write $h$ for the initial height and $v$ for position along the graph. The continuous part of the height equation has drift $\delta\sigma^2$ and variance rate $4h\sigma^2$. Let $\zero(v)$ be the value of $\delta$ at the fold. For a squared Bessel process the boundary threshold is dimension two~\cite[Chap.~XI]{RevuzYor1999}. Theorem~\ref{thm:main} identifies the corresponding contact set in the coupled system. A continuous contact has $\zero(v)<2$ almost surely, even on a fold along which $\zero$ crosses two. If the impulse directions span the tangential space, the support of the contact measure is exactly the closure of this subcritical region. In particular a branch starting over a supercritical point may terminate continuously elsewhere.

The second threshold concerns the probability of a fatal jump. Put $q=\alpha/2$. The normal loss of a small tangent impulse is quadratic in its size, so stable marks of index $\alpha$ give an exit rate of order $h^{-q}$. The normal diffusion acts on time scale $h$. Their product suggests a jump probability of order $h^{1-q}$. This prediction is correct at $\zero(v)<\alpha$. When $\alpha<\zero(v)<2$, excursions away from the fold change the order to $h^{1-\zero(v)/2}$. At equality the two exponents coincide and a logarithm appears. Theorem~\ref{thm:local-order} gives the leading constants for $\zero(v)\le\alpha$, including equality. When $\delta<2$ is constant, Theorem~\ref{thm:flat} relates the same exponents to a reduction of the graph curvature.

\paragraph{Lifetime and algebraic regularity.}
The exit rate alone gives an incomplete estimate of long survival. The accepted losses also oppose a sustained increase of height. By estimating their contribution to the generator on growing functions and on bounded truncations, we prove
\begin{equation*}
 -\log\PP_{h,v}(\zeta>T)\asymp T^{1-q}\qquad(T\to\infty)
\end{equation*}
for every fixed $h>0$, uniformly in $v$ (Theorem~\ref{thm:tail}). At continuous contact the squared norm of the inverse algebraic Jacobian has divergent time integral, whereas every smaller positive power is integrable near the terminal time (Theorem~\ref{thm:singular}). At jump exit the preterminal state remains regular.

\paragraph{Relation to previous work.}
The reduction of regular index-one stochastic differential-algebraic equations to stochastic differential equations is central to the existence theory in~\cite{Winkler2004,Serea2025}. In deterministic systems, loss of algebraic regularity also enters the analysis of singularity-induced bifurcation~\cite{Riaza2002a}. Our stopping problem concerns a trajectory on a selected sheet up to its first loss of regularity or feasibility. The endpoint condition for jumps is closely related to the jump-image condition in stochastic invariance of closed sets~\cite{AbiJaber2017}. Here a positive rate of outward proposals competes with continuous approach to a singular boundary.

Censoring suppresses the proposals that would leave a domain. Bogdan, Burdzy and Chen~\cite{BogdanBurdzyChen2003} studied this construction for symmetric stable processes. For decreasing processes, Du, Toniazzi and Xu~\cite{DuToniazziXu2021} and Berger, Li and Schilling~\cite{BergerLiSchilling2026} studied censored subordinators and the associated fractional operators. In our equations an accepted proposal changes the tangential state and can thereby change both the diffusion and the loss distribution. Even for symmetric noise, censoring on a nonquadratic graph can introduce a tangential drift. We keep both coordinates in the construction and estimate the generator of their joint law.

Section~\ref{sec:model} derives the fold coordinate and states the global assumptions. Section~\ref{sec:construction} relates the original lifetime to the censored path. Sections~\ref{sec:tail} and~\ref{sec:contact} prove the lifetime and contact results. Sections~\ref{sec:small} and~\ref{sec:powers} give the small-height asymptotics and explicit bounds. Section~\ref{sec:computations} treats finite-time sampling, including contacts between successive observed endpoints.

\section{From the algebraic constraint to the normal equation}\label{sec:model}
Near a simple fold, the two algebraic roots separate at the square-root rate in the distance to the boundary of the projected constraint. The curvature of that boundary determines how far a straight tangent displacement moves the state across its level sets. The rank conditions imply the square-root law locally. The global lifetime also depends on the jump rule and on the geometry away from the initial point.

\subsection{A local coordinate for the branch}
Let $g(x,y)=0$ be a system of $k$ algebraic equations, with differential variable $x\in\R^{m+1}$ and algebraic variable $y\in\R^k$. The projection in question sends $(x,y)$ to $x$.

\begin{proposition}[Fold coordinate]\label{prop:fold}
Suppose $g$ is $C^4$ near a zero $(x_*,y_*)$ at which
\begin{equation*}
 \rank Dg=k,\qquad \rank g_y=k-1,\qquad
 \ell g_{yy}[e,e]\ne0\,,
\end{equation*}
where $e$ and $\ell$ span the right and left null spaces of $g_y$. After an affine change of differential coordinates $x=(u,v)$, the constraint has a local parametrization
\begin{equation}
 u=\phi(v)+r^2,\qquad y=\mathcal Y(v,r)\,,\qquad
 h=u-\phi(v)\,. \label{eq:chart}
\end{equation}
Here $\phi$ is $C^4$, $\mathcal Y$ is $C^2$, and $\mathcal Y_r$ is nonzero. On either sheet, for $h>0$ small, the algebraic reconstruction $y=\Phi(x)$ satisfies
\begin{equation}
 s_{\min}(g_y)\asymp|\det g_y|\asymp\sqrt h,\qquad
 \|D\Phi\|\asymp h^{-1/2},\qquad \|D^2\Phi\|\asymp h^{-3/2}\,. \label{eq:conditioning}
\end{equation}
The comparison constants can be chosen uniformly after shrinking the chart.
\end{proposition}
\begin{proof}
Choose $u$ with $\ell g_u\ne0$ and write $y=y_*+ez+Qw$ with $[e,Q]$ invertible. The matrix $[g_u,g_yQ]$ is nonsingular. The implicit function theorem gives $(u,w)=(P(v,z),W(v,z))$. At the given point, differentiation in $z$ gives $P_z=W_z=0$ and
\begin{equation*}
 P_{zz}=-\ell g_{yy}[e,e]/(\ell g_u)\,.
\end{equation*}
Orient $u$ so this is positive. Solve $P_z(v,z_*(v))=0$ and set $\phi(v)=P(v,z_*(v))$. Since $D\phi=P_v(v,z_*(v))$ is $C^3$, the graph is $C^4$. Taylor's formula gives $P-\phi=(z-z_*)^2 a(v,z)$ with positive $C^2$ factor $a$. The coordinate $r=(z-z_*)\sqrt a$ has nonzero $z$-derivative. Projection onto the $e$ coordinate of $y$ shows that $\mathcal Y_r\ne0$.

Along the chart, $g_ye=-g_uP_z-g_yQW_z$. Taking determinants gives $|\det g_y|\asymp |P_z|\asymp |r|$. The other $k-1$ singular values stay bounded above and away from zero. On either sheet $\partial_u r=1/(2r)$ and $\partial_{uu}r=-1/(4r^3)$. In particular $\Phi_{uu}=(r\mathcal Y_{rr}-\mathcal Y_r)/(4r^3)$. The chain rule bounds the remaining derivatives by the same orders.
\end{proof}

We follow the sheet $r>0$ and write $Y=r$. In these coordinates a solution determines the original algebraic variable by $y=\mathcal Y(v,Y)$ up to the first exit from the chart. In a local application a jump outside the chart is a separate exit. To study the entire lifetime we specify a graph and a jump rule on the whole base.

\subsection{The differential variables and the impulses}
Let $N$ be a Poisson random measure with compensator $\dd t\,\nu(\dd z)$ on nonzero $z\in\R^m$. In polar coordinates $z=r\theta$ the measure is
\begin{equation}
 \nu(\dd z)=r^{-1-\alpha}\dd r\,\mu(\dd\theta),\qquad
 0<\alpha<2,\qquad q=\alpha/2,\quad s=1-q\,. \label{eq:stable}
\end{equation}
Here $r$ denotes mark size, and $\mu$ is a finite, nonzero, even measure on $\sph$. Write $\mu_0=\mu(\sph)$. Let $B$ be a vector Brownian motion and $W$ a scalar Brownian motion, independent of each other and of $N$. Use the usual augmentation of their filtration. The initial state is deterministic, with $V_0=v_0$ and $H_0=h_0>0$.

\begin{assumption}\label{ass:model}
The function $\phi\in C^3(\R^m)$ has bounded third derivative and $m_0 I\le D^2\phi\le m_1 I$ for positive constants $m_0,m_1$. The coefficients $b,\eta,A,\sigma,\delta$ are $C^2$ functions of $(v,y)\in\R^m\times\R$. The drift $b$ is vector valued, $\eta$ and $A$ are matrices, and $\sigma,\delta$ are scalar. For $y\ge0$, $|b|\le K(1+|v|)$, $\eta$ is bounded, and
\begin{equation}
 0<a_-\le |A(v,y)\theta|\le a_+,\qquad
 0<\sigma_-\le\sigma\le\sigma_+,\qquad
 0\le d_-\le\delta\le d_+<\infty \label{eq:bounds}
\end{equation}
for every unit vector $\theta$, with $A$ square.
\end{assumption}

In stochastic integrals, coefficients are evaluated at $(V_{t-},Y_{t-})$. With $\Nt=N-\dd t\,\nu$ on $|z|\le1$, the equations are
\begin{align}
 \dd V_t&=b\dd t+\eta\dd B_t
       +\int_{|z|\le1}Az\,\Nt(\dd t,\dd z)
       +\int_{|z|>1}Az\,N(\dd t,\dd z),\notag\\
 \dd U_t&=D\phi(V_{t-})\dd V_t+
 \left[\tfrac12\tr(\eta\eta^\top D^2\phi(V_{t-}))+\delta\sigma^2\right]\dd t
       +2\sigma Y_{t-}\dd W_t,\label{eq:model}\\
 0&=Y_t^2+\phi(V_t)-U_t,\qquad Y_t>0\,.\notag
\end{align}
Thus the continuous tangential motion carries the It\^o correction for the graph. At a mark, the proposed increments are $\Delta V=Az$ and $\Delta U=D\phi(v)Az$. We end the branch before reconstructing an algebraic variable at an infeasible or singular endpoint.

Write $H=U-\phi(V)$ and evaluate functions of $(v,y)$ at $(v,\sqrt h)$ when the state is $(h,v)$. The loss in height at the proposed endpoint is
\begin{equation}
 D(h,v,z)=\phi(v+Az)-\phi(v)-D\phi(v)Az\,. \label{eq:loss}
\end{equation}
It\^o's formula cancels the continuous tangential terms and gives, up to and including a possible terminal proposal,
\begin{equation}
 \dd H_t=\delta\sigma^2\dd t+2\sigma\sqrt{H_{t-}}\dd W_t
       -\int D(H_{t-},V_{t-},z)\,N(\dd t,\dd z)\,. \label{eq:normal}
\end{equation}
Indeed $D\le m_1a_+^2|z|^2/2$, so the small losses are summable on bounded time intervals. The same mark drives the change in $V$ and the downward jump in $H$. The continuous drift is $\delta\sigma^2$, and the continuous variance rate is $4h\sigma^2$. Write $\zero(v)=\delta(v,0)$ for the boundary value of $\delta$.

\subsection{The normal jump measure}
For fixed $(h,v)$ let $\Pi_{h,v}$ be the image of $\nu$ under $z\mapsto D(h,v,z)$. Put
\begin{equation*}
 \begin{array}{lll}
 l=m_0a_-^2/2, & B_-=\mu_0 l^{1+q}/(2u_*), & \Lambda_-=\mu_0 l^q/\alpha,\\[2pt]
 u_*=m_1a_+^2/2, & B_+=\mu_0 u_*^{1+q}/(2l), & \Lambda_+=\mu_0 u_*^q/\alpha\,.
 \end{array}
\end{equation*}

\begin{proposition}[Loss density and exit rate]\label{prop:rate}
The measure $\Pi_{h,v}$ has a density $\pi_{h,v}$. For every $h,w>0$,
\begin{align}
 B_-w^{-1-q}&\le\pi_{h,v}(w)\le B_+w^{-1-q},\notag\\
 \Lambda_-h^{-q}&\le\lambda(h,v):=\Pi_{h,v}([h,\infty))\le\Lambda_+h^{-q}\,. \label{eq:kernel}
\end{align}
As $h\downarrow0$, locally uniformly in $v$,
\begin{equation}
 h^q\lambda(h,v)=\Lambda(v)+O(\sqrt h),\qquad
 \Lambda(v)=\frac1\alpha\int_{\sph}
 \left(\tfrac12 D^2\phi(v)[A(v,0)\theta,A(v,0)\theta]\right)^q\mu(\dd\theta)\,. \label{eq:rate}
\end{equation}
\end{proposition}
\begin{proof}
Fix a direction and put $w(r)=D(h,v,r\theta)$. Then $w(0)=w'(0)=0$ and $2l\le w''(r)\le2u_*$. Its inverse $R_\theta$ on the positive half-line satisfies
\begin{equation*}
 \sqrt{w/u_*}\le R_\theta(w)\le\sqrt{w/l},\qquad
 2lr\le w'(r)\le2u_*r\,.
\end{equation*}
The radial change of variables gives density $R_\theta(w)^{-1-\alpha}/w'(R_\theta(w))$ and tail $R_\theta(h)^{-\alpha}/\alpha$ before angular integration. This proves~\eqref{eq:kernel}. If $k(h,v,\theta)=D^2\phi(v)[A\theta,A\theta]/2$, then $w(r)=kr^2+O(r^3)$ uniformly. Hence $R_\theta(h)=\sqrt{h/k}+O(h)$, and $k(h,v,\theta)=k(0,v,\theta)+O(\sqrt h)$ on tangential compact sets. Substitution proves~\eqref{eq:rate}.
\end{proof}

The quadratic coefficient measures the normal displacement of the endpoint. In a smooth defining coordinate $h(x)$ with inward normal $n=Dh/|Dh|$, an impulse $rT+r^2P/2+o(r^2)$ tangent to first order has boundary loss coefficient
\begin{equation*}
 -\tfrac12\bigl(D^2h[T,T]+Dh\,P\bigr)
   =\tfrac12|Dh|\bigl(\mathrm{II}(T,T)-n\cdot P\bigr),\qquad
 \mathrm{II}(T,T)=-D^2h[T,T]/|Dh|\,.
\end{equation*}
This follows by Taylor expansion. Replacing $h$ by $a(x)h$ with $a>0$ multiplies the boundary coefficient by $a$ because $Dh\,T=0$. At the exit scale $r=O(\sqrt h)$ the ratio of loss to height changes by $O(r)(1+D/h)=o(1)$, since $a$ at the new point differs from its initial value by $O(r)$. For a nonlinear coordinate change the second derivative of the change enters $P$ through the transformed endpoint. In particular, replacing the tangent rule by $\Delta U=\phi(v+Az)-\phi(v)$ makes the loss identically zero on the same graph.

\subsection{Lifetime and contact location}
Let $\zeta$ be the maximal lifetime in $H>0$. Write $\J$ for termination by a mark with $D\ge H_{-}>0$, and $\Ct$ for a finite lifetime with $H_{\zeta-}=0$ and no terminal mark. We call the latter event continuous contact, allowing infinitely many accepted jumps before contact. The \emph{censored process} suppresses each proposal with $D\ge H_-$ in both differential variables, keeping the original small-mark compensation. Its state and lifetime are $(\overline H,\overline V)$ and $\barT$. We use $\lawc,\Ec$ for its law and expectation. Put
\begin{equation}
 \mathcal S=\{v:\zero(v)<2\},\qquad
 \omega_{h,v}(G)=\PP_{h,v}(\Ct,\,V_{\zeta-}\in G)\,. \label{eq:omega}
\end{equation}

\begin{theorem}[Branch lifetime and boundary contact]\label{thm:main}
Under Assumption~\ref{ass:model} there is a pathwise unique maximal strong solution on the chosen sheet. From every $(h,v)$ with $h>0$, the events $\Ct$ and $\J$ exhaust the law and $\PP_{h,v}(\J)>0$. For fixed $h>0$, uniformly in $v$,
\begin{equation}
 -\log\PP_{h,v}(\zeta>T)\asymp T^{1-\alpha/2}\qquad(T\to\infty)\,. \label{eq:main-tail}
\end{equation}
The measure $\omega_{h,v}$ gives zero mass to $\mathcal S^c$. If $\supp\mu$ spans $\R^m$, then
\begin{equation}
 \supp\omega_{h,v}=\overline{\mathcal S}\,. \label{eq:support}
\end{equation}
In particular, in this case both terminal mechanisms have positive probability exactly when $\mathcal S$ is nonempty.

On $\{\barT<\infty\}$ the censored process reaches the fold with $\zero(\overline V_{\barT-})<2$ and finite integrated exit rate. On $\{\barT=\infty\}$ the integrated rate is infinite. If $d_+<2$ then $\barT<\infty$ almost surely. If $\mathcal S$ is empty then $\barT=\infty$ almost surely.
\end{theorem}

In~\eqref{eq:main-tail}, $\asymp$ means bounds above and below by positive constant multiples. The lifetime has all positive moments and $\E e^{a\zeta}=\infty$ for every $a>0$. The support in~\eqref{eq:support} can contain critical points even though the contact measure assigns them zero mass. The distinction matters when $\zero$ crosses two along the fold.

\section{Killing and censoring}\label{sec:construction}
The constraint determines which marks are fatal. Removing those marks from a compensated integral can change its drift, even for symmetric driving noise. We first bound that change and then construct both laws from the same local equations.

\subsection{Local solutions and their endpoints}
For $D=D(h,v,z)$ set
\begin{equation}
 j(h,v)=\int_{\{|z|\le1,\,D\ge h\}}Az\,\nu(\dd z)\,. \label{eq:drift}
\end{equation}
In the censored $V$ equation the integrals in~\eqref{eq:model} are restricted to $D<h$ and the drift becomes $b-j$. In~\eqref{eq:normal} only the integral over $D<h$ remains in the jump term. In particular, the normal loss retains its uncompensated form.

\begin{lemma}\label{lem:corr}
The vector $j$ is bounded and $|j(h,v)|=O(h^{1-q})$ uniformly in $v$ as $h\downarrow0$. For quadratic $\phi$ it vanishes.
\end{lemma}
\begin{proof}
For fixed $h>0$ the domain of integration stays away from $z=0$. Pair $\theta$ and $-\theta$ using evenness. The two radial thresholds $R_{\pm\theta}(h)$ have the same leading term $\sqrt{h/k(h,v,\theta)}$, with uniform errors $O(h)$. For small $h$ both are below one and of order $\sqrt h$. The absolute value of the residual radial integral is bounded by a constant times $h\,h^{-\alpha/2}$, since its integrand is $r^{-\alpha}$. Away from zero the radial cutoff has a uniform positive lower bound. For a quadratic graph the thresholds agree exactly.
\end{proof}

\begin{proposition}\label{prop:existence}
Both equations have pathwise unique strong solutions up to their minimal lifetimes. They are strong Markov processes. Every finite lifetime is a continuous contact or, for the original process, a terminal proposal. The preterminal tangential limit exists at every finite lifetime.
\end{proposition}
\begin{proof}
Work first in $\varepsilon<h<M$, $|v|<M$. Choose $0<r_*<1$ with $u_*r_*^2<\varepsilon$. All smaller marks are accepted. The reconstructed coefficients are Lipschitz on the compact closure. For small marks the tangential increments and their state derivatives are $O(|z|)$, and the normal losses and their derivatives are $O(|z|^2)$ by Taylor's formula. Compensating the small losses for the local existence argument thus gives a Lipschitz drift and square-integrable Lipschitz bounds for the martingale integrands. With cutoffs in the state variables, the Lipschitz construction for jump equations applies~\cite[Chap.~6]{Applebaum2009}.

Interlace the finitely many proposals with $|z|\ge r_*$ on each bounded time interval. The compensation over $r_*\le|z|\le1$ vanishes by symmetry before testing proposals. Apply the jump if $D<h$, and otherwise kill the original process or leave the censored state fixed. Rewriting the accepted small proposals as a compensated integral gives precisely~\eqref{eq:drift} with a minus sign. Nested constructions agree up to their common exit time. Restarting this pathwise construction with the independent future increments at a stopping time proves the strong Markov property. Reconstruction by $Y=\sqrt H$ and $U=H+\phi(V)$ gives~\eqref{eq:model} up to termination.

For either law, the tangential martingales from the continuous and small-mark terms have bounded predictable quadratic variation rates. Their integrands can be stopped at the lifetime. On bounded time intervals these martingales have finite suprema and left limits, and the finitely many large marks have finite total size almost surely. Lemma~\ref{lem:corr} and the linear growth of $b$ now give a pathwise Gronwall bound for $V$ and a finite limit at a finite lifetime. For the height, stop at the first alive upper passage to $M$, at time $T$, and at interior localization boundaries. Downward jumps, with cemetery height zero, give
\begin{equation}
 \PP\{\text{alive upper passage to }M\text{ by }T\}
 \le (h_0+d_+\sigma_+^2 T)/M \label{eq:nonexplosion}
\end{equation}
after removing the other stops. The argument uses the nonnegative stopped height and the continuous upper crossing. It applies under either law.

Consequently the continuous normal martingale has finite quadratic variation on bounded intervals up to the lifetime, by upper localization. The small losses are bounded in sum by $u_*\int_{|z|\le1}|z|^2N$, and large proposals are locally finite. Thus both coordinates have left limits. An interior limit permits continuation unless a proposal terminates the branch. A zero limit is announced by $\tau_n=n\wedge\inf\{t<\zeta:H_t<1/n\}$, with $\inf\varnothing=\infty$, and likewise under censoring. These times tend to infinity on the other paths, since positive paths have no upward jumps and any fatal mark has positive preterminal height. No Poisson atom occurs there, since the time intensity is diffuse on every finite-intensity mark strip. Equivalently, the expected count in a strip at an announced time vanishes by compensation. This leaves precisely the alternatives stated.
\end{proof}

\subsection{The rate along a surviving path}
Let $f^\dagger=f$ for $h>0$ and $f^\dagger=0$ for $h\le0$. Set $f$ to zero at the cemetery state. In the interior the killed generator is
\begin{align}
 \Ak f&=\loc f+\Vop f+
 \int\bigl[f^\dagger(h-D,v+Az)-f(h,v)
          -\ind_{\{|z|\le1\}}\nabla_v f\cdot Az\bigr]\nu(\dd z),\label{eq:gen}\\
 \loc f&=\sigma^2(\delta f_h+2h f_{hh}),\qquad
 \Vop f=b\cdot\nabla_v f+\tfrac12\tr(\eta\eta^\top D_v^2 f)\,.\notag
\end{align}
The formula holds first for compactly supported $C^2$ functions. The censored generator $\Ac$ uses $b-j$ and restricts the integral to $D<h$. Direct subtraction gives $\Ak f=\Ac f-\lambda f$. For functions of $h$ alone this reads
\begin{align}
 \Ac f&=\loc f+\int_0^h[f(h-w)-f(h)]\pi_{h,v}(w)\dd w,\notag\\
 \Ak f&=\loc f+\int_0^\infty[f^\dagger(h-w)-f(h)]\pi_{h,v}(w)\dd w\,. \label{eq:height-generator}
\end{align}
The coefficients on the right may still depend on $v$.

\Needspace{6\baselineskip}
\begin{proposition}[Survival and the two causes]\label{prop:survival}
Let $I_t=\int_0^t\lambda(\overline H_u,\overline V_u)\dd u$ for $t<\barT$, with its limiting value at $\barT$, possibly infinite. For $T>0$ and Borel $G\subset\R^m$,
\begin{align}
 \PP(\zeta>T)&=\Ec[e^{-I_T}\ind_{\{T<\barT\}}],\label{eq:survival}\\
 \PP(\J,\,\zeta\le T)&=\E\int_0^{T\wedge\zeta}\lambda(H_t,V_t)\dd t
   =\Ec\int_0^{T\wedge\barT}e^{-I_t}\dd I_t,\label{eq:jump}\\
 \PP(\Ct,\,\zeta\le T,\,V_{\zeta-}\in G)
   &=\Ec[e^{-I_{\barT}}\ind_{\{\barT\le T,\,\overline V_{\barT-}\in G\}}]\,.\label{eq:contact}
\end{align}
A product with a vanishing indicator is taken as zero and $e^{-\infty}=0$.
\end{proposition}
\begin{proof}
In the local construction take two independent proposal measures above $r_*$, each of intensity $\dd t\,\nu$ on this strip. Use the first for accepted marks and the second for rejected marks, testing both against the same censored state. The censored path uses only the first stream and the smaller noises. Conditional on that path, the first rejected point from the second stream has survival factor $e^{-I_t}$ up to local exit.

To identify the killed law, condition on the driving Brownian paths and smaller marks on the bounded time interval. Between selected proposals the path from the last selected state is then determined. The two complementary tests split the instantaneous mark intensity into disjoint restrictions whose sum is $\nu$ on the strip. The next selected time thus has the original exponential waiting law and its mark the original normalized strip measure, up to local exit. Iteration gives the original interlacing law until killing. Equivalently, among proposals of the union, the independent fair stream label selects a point with probability $1/2$ for each given mark and pre-jump state.

Exhaustion identifies the original lifetime in law with the earlier of censored contact and passage of $I$ through an independent unit exponential. The integral is finite on every compact time interval before $\barT$. A tie with a finite terminal value of $I$ has conditional probability zero. Conditioning gives~\eqref{eq:survival}--\eqref{eq:contact}. Compensation of the original terminal count, which is at most one, gives the first equality in~\eqref{eq:jump}, also with any predictable restriction on the pre-jump state.
\end{proof}

\paragraph{Stopping the generator identities.}
In what follows we apply It\^o's formula first up to a bounded time and the exit from a compact subset of the open state space. For small marks, Taylor's formula on a slightly larger compact gives the square-integrable martingale and integrable remainder bounds used above. Larger proposals have finite rate. A landing near zero is integrable for $|\log h|$ and for $h^p$ with $p>-1$, by~\eqref{eq:kernel} with the pre-jump height bounded away from zero. Thus one may compensate these proposals in $L^1$, including the overshoot at the stopping time. If $F\ge0$ and $\Ak F\le-w\le0$, dropping the nonnegative terminal value and exhausting gives
\begin{equation}
 \E\int_0^\zeta w(H_t,V_t)\dd t\le F(h_0,v_0)\,. \label{eq:dynkin}
\end{equation}
We retain the terminal value for exit estimates. The same reasoning applies to $\Ac$ and to time-dependent tests. For bounded terminal values with specified limits at contact we use dominated convergence, and for nonnegative integrals monotone convergence.

\section{The order of the survival probability}\label{sec:tail}
A bound based only on fatal marks neglects the height lost to accepted marks. To see their effect, consider an increasing test function with logarithmic derivative $t$. The jump term then involves the Laplace exponent of a decreasing jump process, of order $t^q$. At large heights the diffusion contributes a term of order $ht^2$. Balancing the two suggests $t\asymp h^{-1/(2-q)}$. This scale determines the height at which we truncate the test functions.

\begin{theorem}\label{thm:tail}
Put
\begin{equation*}
 \gamma=\frac{1-q}{2-q},\qquad \beta=\frac q{2-q}\,.
\end{equation*}
There are positive constants $c,C$, depending only on the uniform bounds and the mark law, such that for $M\ge\max(1,h)$ and $T>0$,
\begin{align}
 \PP_{h,v}(\zeta>T)
 &\le e^{C(1+h)^\gamma}
       \left(e^{-c M^\gamma}+e^{-cT M^{-\beta}}\right),\label{eq:tailup}\\
 \PP_{h,v}(\zeta>T)
 &\ge C^{-1}(h/M)^2\exp\bigl(-C M^\gamma-C T M^{-\beta}\bigr)\,.\label{eq:taildown}
\end{align}
In particular~\eqref{eq:main-tail} holds.
\end{theorem}
\begin{proof}
\emph{Upper estimate.}
Set $F(h)=\exp(a(1+h)^\gamma)$ and $t=a\gamma(1+h)^{\gamma-1}$. Concavity of $\log F$ gives $F^\dagger(h-w)/F(h)\le e^{-tw}$ for all $w>0$. Integration by parts gives $\int_0^\infty(1-e^{-tw})w^{-1-q}\dd w=\Gamma(1-q)t^q/q$. Hence
\begin{equation*}
 \frac{\Ak F}{F}\le
 \sigma_+^2(d_+t+2ht^2)-B_-\frac{\Gamma(1-q)}q t^q\,.
\end{equation*}
Since $t^{1-q}\le(a\gamma)^{1-q}$ and $ht^{2-q}\le(a\gamma)^{2-q}$, we may fix $a>0$ so small that $\Ak F\le-c(1+h)^{-\beta}F$. Stop $e^{c(1+M)^{-\beta}u}F(H_u)$ at killing, time $T$ or the first alive upper passage to $M$. Its expectation is at most $F(h)$, by localization and nonnegativity. On upper passage its value is at least $F(M)$, and on survival without upper passage at least $e^{c(1+M)^{-\beta}T}$. This proves~\eqref{eq:tailup} after adjusting constants.

\emph{Lower estimate.}
For $a>0$ now large, put $G(h)=h^2e^{a h^\gamma}$, $k=2+a h^\gamma$ and $m_h=hG'/G=2+a\gamma h^\gamma$. Then
\begin{equation*}
 h^2G''/G=m_h^2-m_h+a\gamma^2 h^\gamma\ge m_h^2/2\,.
\end{equation*}
For $0<w<h$, the inequality $1-x^\gamma\le-\log x$ for $0<x\le1$ gives $G(h-w)/G(h)\ge(1-w/h)^k$. With the zero extension, the relative loss is at most $\min(1,kw/h)$ for all $w>0$. Therefore
\begin{equation}
 \frac{\Ak G}{G}\ge \sigma_-^2 m_h^2/h-C_1 k^q h^{-q}\ge0\,, \label{eq:gsub}
\end{equation}
where the first inequality uses $\delta\ge0$ and the upper density bound. The second holds for sufficiently large $a$ since $m_h\ge\gamma k$ and $k^{2-q}\ge a^{2-q}h^{1-q}$.

Choose a nondecreasing concave $C^2$ function $g$ on $[0,\infty)$ equal to the identity on $[0,1]$ and constant $g_\infty$ on $[2,\infty)$. Such a function is obtained by integrating a smooth decreasing cutoff. Put $f_M(h)=g(G(h)/G(M))/g_\infty$. At $h\le M$,~\eqref{eq:gsub} implies $\Ak f_M\ge0$ because all jumps decrease height. For $h\ge M$, concavity and $g(0)=0$ give
\begin{equation*}
 \frac{f_M^\dagger(h-w)}{f_M(h)}\ge\frac{G^\dagger(h-w)}{G(h)}\,.
\end{equation*}
The relative jump loss is thus at most $C_1 k^q h^{-q}\le C_2 h^{-\beta}$. The only negative continuous contribution can come from $g''$. On its support $1\le G(h)/G(M)\le2$, so after division by $f_M$ its magnitude is at most $C_3 h(G'/G)^2\le C_4 h^{-\beta}$. This proves $\Ak f_M\ge-C M^{-\beta} f_M$ everywhere.

The stopped submartingale $e^{C M^{-\beta}u}f_M(H_u)$ is bounded for $u\le T$, and $f_M$ vanishes at contact and killing. Removing the stops gives
\begin{equation*}
 \PP_{h,v}(\zeta>T)\ge e^{-C T M^{-\beta}}f_M(h)
 =e^{-C T M^{-\beta}}\frac{h^2 e^{a(h^\gamma-M^\gamma)}}{g_\infty M^2}
 \qquad(h\le M)\,.
\end{equation*}
Finally take $M=T^{2-q}$ for large $T$. Both $M^\gamma$ and $TM^{-\beta}$ equal $T^{1-q}$, and $\log M=o(T^{1-q})$.
\end{proof}

It follows that $\zeta$ is finite almost surely. Integration of the upper estimate gives all positive moments, while the lower estimate and $e^{aT}\PP(\zeta>T)\le\E e^{a\zeta}$ exclude every positive exponential moment. By~\eqref{eq:survival} and bounded convergence,
\begin{equation}
 \Ec[e^{-I_\infty}\ind_{\{\barT=\infty\}}]=0\,. \label{eq:infhaz}
\end{equation}
Moreover $\lambda>0$ and $\zeta>0$ almost surely, so~\eqref{eq:jump} gives $\PP(\J)>0$. The upper estimate uses the power-law lower bound on the density even at large losses. For bounded marks the instantaneous exit rate can vanish at large heights.

\section{Where can the branch reach the fold?}\label{sec:contact}
At a point with $\zero(v)<2$, a small height leaves little time for a fatal jump. The difficulty at $\zero(v)=2$ is different. The tangential process may approach that point entirely through states where $\delta<2$. A barrier depending only on height would then use the wrong sign for the drift. We use a function that diverges only on approach to the nonaccessible part of the fold.

\subsection{Exclusion of critical and supercritical contact}
\begin{lemma}\label{lem:critical}
At a finite censored lifetime, $\zero(\overline V_{\barT-})<2$ almost surely.
\end{lemma}
\begin{proof}
On a tangential compact set write
\begin{equation}
 d(v)=(2-\zero(v))_+,\quad R=h+d(v)^4,\quad
 F=-\log R-R^\rho,\quad 0<\rho<\min(1/4,1-q)\,. \label{eq:jointbar}
\end{equation}
Use a smooth cutoff in $R$ beyond $R=1$ and add a constant to make $F$ nonnegative. The fourth power is $C^2$ across $d=0$. Uniformly on the compact set as $R\downarrow0$,
\begin{equation*}
 |\nabla_v R|=O(R^{3/4}),\quad |D_v^2R|=O(R^{1/2}),\quad
 \delta(v,\sqrt h)\ge2-O(R^{1/4})\,.
\end{equation*}
The last inequality uses $\delta(v,\sqrt h)-\zero(v)=O(\sqrt h)$. In the normal direction,
\begin{align*}
 \loc(-\log R)&=\sigma^2\frac{(2-\delta)h-\delta d^4}{R^2}
                       \le C R^{-3/4},\\
 \loc R^\rho&=\rho\sigma^2 R^{\rho-2}
     [(\delta-2+2\rho)h+\delta d^4]\ge cR^{\rho-1}
\end{align*}
for sufficiently small $R$. For $f=-\log R$ or $R^\rho$, write $a=0$ or $\rho$, respectively. Tangential drift and diffusion, including the correction in Lemma~\ref{lem:corr}, contribute at most $C R^{a-1/2}$ in absolute value.

We bound the accepted jump term by $C R^{a-q}$. Accepted marks have $|z|\le\sqrt{h/l}$, so for small $R$ all endpoints lie in a fixed larger compact set in $v$. For $|z|\le c_1\sqrt R$ with $c_1$ small, the values of $R$ along the segment to $(h-D,v+Az)$ are comparable to the starting value. Indeed $d$ is locally Lipschitz, and the change of $d^4$ is bounded by $C(d^3|z|+|z|^4)$, while $D\le u_*|z|^2$. Changing height first or last and expanding in $v$ now gives
\begin{equation*}
 |f(h-D,v+Az)-f(h,v)-\nabla_v f(h,v)\cdot Az|
       \le C R^{a-1}|z|^2\,.
\end{equation*}
Integration gives the claimed order. For larger accepted marks, $h>D\ge l c_1^2 R$ and the new value $R'$ lies between $h-D$ and $CR$. The same absolute increment is bounded by
\begin{equation*}
 C R^a\bigl(1+|\log(1-D/h)|\bigr)\,.
\end{equation*}
Here the linear term is bounded using $|\nabla_v f|\le C R^{a-1/4}$. Integrate over $l c_1^2 R\le D<h$ using~\eqref{eq:kernel}. The logarithm is integrable at the upper endpoint and $h\asymp R$ in this part of the integral.

Since $\rho<1/4$ and $\rho<1-q$, the negative term $-cR^{\rho-1}$ dominates all the upper bounds. Thus $\Ac F\le0$ for $R<R_0$ on each fixed compact set, with $R_0$ chosen accordingly. Starting there, stop on leaving this region or entering $R\le\varepsilon$, with the interior localizations of Section~\ref{sec:construction}. The chance of such an entry before exit is at most $F(h,v)/\inf_{0<R\le\varepsilon}F$, which tends to zero. A finite contact at a point with $\zero\ge2$ would have $R\to0$ and a finite tangential limit. From some rational time onward the path would stay in one such region inside a ball of integer radius. Applying the estimate at these countably many times excludes this event.
\end{proof}

\subsection{Contact in a subcritical neighbourhood}
For $p>0$ the jump term on $h^p$ is nonpositive under either law. In a region where $\delta\le d_*<2$, set
\begin{equation}
 0<p<\min(1-d_*/2,s),\qquad a_p=\sigma_-^2 p(2-d_*-2p)\,.
 \label{eq:p}
\end{equation}
Then $\Ak h^p,\Ac h^p\le-a_p h^{p-1}$. The two restrictions on $p$ ensure a strict drift bound and integrability of the exit rate, respectively.

\begin{lemma}\label{lem:local}
Let $B_0$ be an open ball with $\overline B_0\subset\mathcal S$. Choose $L>0$ and $d_*<2$ such that $\delta(v,\sqrt h)\le d_*$ for $v\in\overline B_0$, $0\le h\le L$. Let $\tau$ be the first exit from $(0,L)\times B_0$, including termination. For either law and initial state $(h,v)$ in this set,
\begin{align}
 \E\int_0^\tau H_t^{p-1}\dd t&\le h^p/a_p,\qquad
 \E\tau\le h^pL^{1-p}/a_p,\label{eq:local-occ}\\
 \E\int_0^\tau\lambda(H_t,V_t)\dd t&\le
                   \Lambda_+ h^p L^{s-p}/a_p\,.\label{eq:local-rate}
\end{align}
Here and below one uses the barred variables and censored expectation for that law. Under the original law, uniformly for $v$ in the concentric half-ball,
\begin{equation}
 \PP_{h,v}(\Ct,\,V_{\zeta-}\in\overline B_0)\ge1-C h^p\,. \label{eq:local-contact}
\end{equation}
\end{lemma}
\begin{proof}
Apply the stopped power inequality and use $H^{p-1}\ge L^{p-1}$ and $H^{-q}\le L^{s-p}H^{p-1}$. Keeping the value $L^p$ at upper exit bounds its probability by $(h/L)^p$. The probability of termination by a mark up to exit is bounded by~\eqref{eq:local-rate} under the original law.

To bound the remaining exit probability take a smooth function $\chi(v)$ between zero and one, zero on the half-ball and one outside $B_0$. For $v\in B_0$ the original generator satisfies $\Ak\chi\le C_{B_0}$ uniformly in height. Replacing the killed endpoint by $\chi(v+Az)$ increases the integral, and the full tangential jump term is bounded by Taylor expansion for $|z|\le1$ and finite intensity otherwise. Stopping gives probability at most $C_{B_0}\E\tau$ for an alive tangential exit from the half-ball initial state. On all other paths the branch contacts the fold with limit in $\overline B_0$.
\end{proof}

\begin{corollary}[Censored lifetime]\label{cor:censor}
Almost surely under the censored law, $I_{\barT}<\infty$ if and only if $\barT<\infty$. If $d_+<2$, both $\barT$ and $I_{\barT}$ are finite almost surely and $\Ec I_{\barT}<\infty$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:critical}, every finite contact outside a null set eventually lies in a subcritical neighbourhood as in Lemma~\ref{lem:local}. Use a countable cover by such balls with rational data and restart at a rational time after the last entrance. Bound~\eqref{eq:local-rate} gives finiteness of the remaining integral. The earlier part is finite by interior localization. The reverse implication follows from~\eqref{eq:infhaz}.

For $d_+<2$, choose $p$ by~\eqref{eq:p} with $d_*=d_+$. The height bound holds throughout the state space. Stopping at the boundary or $L>h$ gives finite mean exit time at most $h^p L^{1-p}/a_p$ and probability of upper exit at most $(h/L)^p$. On infinite lifetime the process must exit through every upper level. Letting $L\to\infty$ rules this out. For the expectation use
\begin{equation}
 \Ac h^p\le-a_p h^{p-1}-B_- b_q(p)h^{p-q},\qquad
 b_q(p)=\int_0^1[1-(1-u)^p]u^{-1-q}\dd u>0\,. \label{eq:censor-power}
\end{equation}
The right side is at most $-c h^{-q}$ because $a_p h^{p-s}+B_- b_q(p)h^p$ has a positive infimum. Now~\eqref{eq:dynkin} and~\eqref{eq:kernel} give $\Ec I_{\barT}\le \Lambda_+ h^p/c$.
\end{proof}

\subsection{Reaching a prescribed part of the fold}
The cost in height of a tangent displacement is quadratic. Splitting a displacement into $n$ steps can therefore reduce the total loss to order $1/n$. This observation allows control of the contact location even when the tangential Brownian coefficient vanishes.

\begin{lemma}\label{lem:reach}
Suppose $\supp\mu$ spans $\R^m$. Fix an interior initial state, $\varepsilon>0$ and a nonempty open ball $B_1$. There is a bounded stopping time $\tau$ with $\PP(\tau<\zeta,\,0<H_\tau<\varepsilon,\,V_\tau\in B_1)>0$.
\end{lemma}
\begin{proof}
Choose $m$ directions $\theta_i\in\supp\mu$ forming a basis. Both signs occur in the support. Write $w$ for the centre of $B_1$ and $x=w-v_0$. Choose $0<d<\min(\varepsilon,h_0/4)$. At the beginning of each of $n$ blocks of deterministic proposals, express $x=\sum_i c_i A(v,\sqrt h)\theta_i$ at the current state. The $c_i$ are uniformly bounded by~\eqref{eq:bounds} and the fixed basis. Apply marks $c_i\theta_i/n$ successively, omitting zero marks. On a compact tube about the segment from $v_0$ to $w$ and with $h\in[h_0/2,2h_0]$, each block changes $v$ by $x/n+O(n^{-2})$ and loses $O(n^{-2})$ in height. Indeed, during one block the state changes by $O(n^{-1})$ and $A(v,\sqrt h)$ is Lipschitz there. Summing the errors verifies inductively that the tube and height restrictions hold for large $n$. The endpoint is within $O(1/n)$ of $w$.

Fix such a finite sequence, ending inside the concentric quarter-ball with height above $3h_0/4$. By continuity the same strict margins hold in small open neighbourhoods of the chosen marks. Each has positive intensity. Choose $0<r_*<1$ below the minimum mark size in their closures and so small that $u_*r_*^2<d/2$. Prescribe one proposal from each neighbourhood in successive disjoint time windows in $[0,t]$ and no other mark of radius at least $r_*$. This event has positive probability. Conditional on the finite proposals, the smaller marks and the Brownian motions retain their laws. Between proposals and before compact exit the drifts have integrals $O(t)$, the martingales have expected squared suprema $O(t)$ by Doob's inequality, and the sum of small normal losses has expectation $O(t)$. The estimates are uniform over the prescribed times. Induction over the fixed number of continuous jump maps shows that for sufficiently small $t$ the state ends inside the concentric third-ball with height in $[h_0/2,3h_0/2]$, alive, with positive probability. If $x=0$ this first step can be omitted.

From there, on a fresh interval of length $t$, require no mark of size at least $r_*$. Under an equivalent Brownian law on this interval write $\dd W=\dd W'-K\dd u/t$ with $W'$ Brownian. This constant shift leaves $B$ and the marks unchanged in law. Stop on reaching $H\le d$, reaching $H\ge2h_0$, leaving $B_1$, or at time $t$. Every proposal before stopping is safe since its loss is less than $d/2$. The same stopped martingale estimates, now with $W'$, keep $V$ inside $B_1$ and the absolute value of the normal martingale below $h_0/8$ with probability tending to one as $t\downarrow0$. On this event the upper exit is impossible for small $t$. Without a lower exit we would have
\begin{equation*}
 H_t\le 3h_0/2+d_+\sigma_+^2 t+h_0/8-2K\sigma_-\sqrt d\,,
\end{equation*}
which is negative for fixed sufficiently large $K$ and small $t$. A lower exit lands in $[d/2,d]$. Use the first interval followed by this bounded stopping rule, stopping at the end of the first interval or at earlier death if the first step fails. Equivalence of the laws and the Markov property give the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:existence} and Theorem~\ref{thm:tail} give the lifetime assertions and the argument after~\eqref{eq:infhaz} gives positive jump probability. Lemma~\ref{lem:critical} and~\eqref{eq:contact} exclude contact off $\mathcal S$ under both laws. Corollary~\ref{cor:censor} supplies the claims about the integrated rate. If an open set meets $\mathcal S$, choose a ball with closure in their intersection. By Lemma~\ref{lem:reach} the process can reach the half-ball alive at a height small enough for~\eqref{eq:local-contact} to exceed $1/2$. Restart there. This gives positive contact mass in the given open set and proves~\eqref{eq:support}.
\end{proof}

\subsection{Singular reconstruction along a path}
The reconstruction in Proposition~\ref{prop:fold} becomes singular at contact. To quantify the time spent near this singularity, define
\begin{equation}
 Q_t=\int_0^t \frac{\sigma(V_u,Y_u)^2}{H_u}\dd u,\qquad t<\zeta\,.
 \label{eq:clock}
\end{equation}

\begin{theorem}[Accumulated singularity]\label{thm:singular}
On $\J$, $Q_{\zeta-}<\infty$. On $\Ct$, almost surely,
\begin{equation}
 Q_t\longrightarrow\infty,\qquad
 \lim_{t\uparrow\zeta}\frac{\log H_t}{Q_t}=\zero(V_{\zeta-})-2<0\,.
 \label{eq:loglaw}
\end{equation}
For a reconstruction as in Proposition~\ref{prop:fold} in a chart containing the contact point, the integral of $\|g_y^{-1}\|^a$ over the final part of the path is finite when $0<a<2$ and diverges for $a\ge2$. The same criterion holds for $\|D\Phi\|^a$.
\end{theorem}
\begin{proof}
A positive path with no upward jumps stays bounded away from zero on each compact time interval before death, and up to the left of a fatal mark by its positive pre-jump height. At continuous contact the accepted logarithmic losses have finite sum almost surely. Indeed their rate is bounded by
\begin{equation}
 B_+ A_q h^{-q},\qquad A_q=\int_0^1-\log(1-u)\,u^{-1-q}\dd u<\infty\,. \label{eq:lograte}
\end{equation}
By~\eqref{eq:jump} and the lower bound on $\lambda$, even the expected sum up to death is finite. For $t<\zeta$, It\^o's formula gives
\begin{equation*}
 \log H_t=\log h_0+\int_0^t(\delta-2)\dd Q_u+M_t
                  +\sum_{0<u\le t}\log(H_u/H_{u-}),\qquad
 \langle M\rangle_t=4Q_t\,,
\end{equation*}
where $M$ is the continuous local martingale $2\int\sigma H_{-}^{-1/2}\dd W$. If $Q$ had a finite limit at contact, $M$ would converge and the right side would have a finite limit. This contradicts $H_t\to0$. By the Brownian time change for continuous local martingales~\cite[Chap.~V]{RevuzYor1999}, $M_t/Q_t\to0$. Taking the $Q$-average of the drift proves~\eqref{eq:loglaw}.

Finally $\dd t=H_t\sigma^{-2}\dd Q_t$. By~\eqref{eq:conditioning} either integral in the assertion is comparable near contact to $\int H_t^{1-a/2}\dd Q_t$. Equation~\eqref{eq:loglaw} gives exponential decay of $H$ in this clock, proving the criterion including divergence at equality.
\end{proof}

\begin{example}[A nonquadratic fold]\label{ex:cross}
In two tangential dimensions let $\phi(v)=|v|^2+\epsilon(1-\cos v_1)$ with $0<\epsilon<1$, $A=I$, $\sigma=1$, $b=\eta=0$, and $\delta=2+\tfrac12\tanh v_2$. One may add a bounded nonnegative feedback term $y^2/(1+y^2)$ to $\delta$ without changing $\mathcal S$. If the spectral measure charges both signs of both coordinate axes, the contact measure has support $\{v_2\le0\}$ and is concentrated on $\{v_2<0\}$. If $\supp\mu\subseteq\{\pm e_1\}$, $V_2$ is constant. For $v_{0,2}\ge0$ no continuous contact is possible even though $\mathcal S$ is nonempty.
\end{example}

\section{Jump exit from a small initial height}\label{sec:small}
The exit rate diverges as $h^{-q}$, yet the probability that a jump ends the branch tends to zero near any strictly subcritical point. The rate of convergence depends on a second threshold. Set
\begin{equation*}
 J(h,v)=\PP_{h,v}(\J),\qquad \nu_0(v)=1-\zero(v)/2\,.
\end{equation*}
With the coefficients frozen at the boundary, $h^{\nu_0(v)}$ is harmonic for the continuous normal operator. A forcing term of order $h^{-q}$ has a power solution of order $h^s$ except when these powers coincide.

\begin{theorem}[Local orders and leading constants]\label{thm:local-order}
Fix $v_0\in\mathcal S$ and write $b_0=\nu_0(v_0)>0$, $\sigma_0=\sigma(v_0,0)$. As $h\downarrow0$,
\begin{equation}
 \begin{array}{ll}
 b_0>s: &\displaystyle J(h,v_0)\sim
     \frac{\Lambda(v_0)}{2s(b_0-s)\sigma_0^2}\,h^s,\\[9pt]
 b_0=s: &\displaystyle J(h,v_0)\sim
     \frac{\Lambda(v_0)}{2s\sigma_0^2}\,h^s\log(1/h),\\[6pt]
 0<b_0<s: &\displaystyle J(h,v_0)\asymp h^{b_0}\,.
 \end{array} \label{eq:local-orders}
\end{equation}
In particular, the logarithmic case occurs at $\zero(v_0)=\alpha$, even if the boundary value varies through $\alpha$ near $v_0$.
\end{theorem}

\subsection{A variable exponent in the generator}
A fixed power slightly below $b_0$ would lose the endpoint exponent. We keep the exponent variable and estimate the tangential derivatives that this introduces. Choose an open ball $B_0$ about $v_0$ with closure in $\mathcal S$. Extend $\nu_0$ from a neighbourhood of $\overline B_0$ to a $C^2$ function $b_*(v)$ with bounded derivatives and range in $[b_-,b_+]$, where $0<b_-<b_0<b_+$. This is possible after shrinking the ball by using a smooth cutoff to $b_0$. The interval may be arbitrarily short. Write
\begin{equation*}
 \loc_0=\sigma(v,0)^2(\zero(v)\partial_h+2h\partial_{hh}),\qquad
 \ell_h=1+|\log h|\,.
\end{equation*}

\begin{lemma}\label{lem:var}
For $0<h<1/2$ let $f$ be any of
\begin{equation}
 h^{b_*(v)},\qquad h^s,\qquad
 \frac{h^s-h^{b_*(v)}}{b_*(v)-s}
   =\log(1/h)\int_0^1 h^{s+t(b_*(v)-s)}\dd t\,.
 \label{eq:divided}
\end{equation}
The integral defines the value also at $b_*=s$. With $a$ equal to $b_-$, $s$, or $\min(b_-,s)$, respectively, uniformly on $\overline B_0$,
\begin{equation}
 |\Ak f-\loc_0 f|\le C\ell_h^3\bigl(h^{a-1/2}+h^{a-q}\bigr)\,.
 \label{eq:powererror}
\end{equation}
The estimate holds also after multiplication by a smooth compactly supported function of $v$, and for a fixed positive power $h^r$ with $a=r$.
\end{lemma}
\begin{proof}
The functions, their first two tangential derivatives, and $h f_h,h^2 f_{hh}$ are bounded by $C h^a\ell_h^3$, uniformly for all $v$. This follows by differentiating~\eqref{eq:divided} under the integral. Replacing the continuous normal coefficients by their boundary values costs at most $C h^{a-1/2}\ell_h^3$ on the ball. The tangential diffusion and drift cost at most $C h^a\ell_h^3$.

In~\eqref{eq:gen} insert $f(h,v+Az)$ as an intermediate value. At fixed $h$, Taylor's formula for the small tangential marks, and boundedness for the large ones, give an integral of order $h^a\ell_h^3$. For the remaining difference at $v+Az$, use the height derivative when $D<h/2$ and the uniform function bound otherwise. Since $\sup_{0<x\le h}x^a\ell_x^3\le C_a h^a\ell_h^3$, the resulting bound is $C h^a\ell_h^3\min(1,D/h)$, including fatal marks. Its integral is $O(h^{a-q}\ell_h^3)$ by~\eqref{eq:kernel}.
\end{proof}

\subsection{Exit from a neighbourhood}
Let $\tau$ be as in Lemma~\ref{lem:local}, for the original process started at $(h,v_0)$. The event $\tau<\zeta$ denotes an alive exit. For $b_0\le s$, take the exponent interval so narrow that
\begin{equation}
 b_+<r<\min(1,b_-+1/2,b_-+s)\,. \label{eq:rchoice}
\end{equation}
For $v\in\overline B_0$ the frozen operator satisfies
\begin{equation}
 \loc_0 h^p=2\sigma(v,0)^2p(p-\nu_0(v))h^{p-1}\,, \label{eq:frozenpower}
\end{equation}
with $p$ held fixed in the height derivatives. Thus for $g=h^{b_*(v)}-h^r$, Lemma~\ref{lem:var} gives $\Ak g\le-c h^{r-1}$ for small $L$. Indeed $r-1$ is strictly smaller than both error exponents for $h^{b_*}$. The test is positive on $0<h\le L<1$ for all $v$ and uniformly positive at $L$. Stopping gives $\E\tau+\PP(\text{alive upper exit})=O(h^{b_0})$. The tangential cutoff used in Lemma~\ref{lem:local} then yields
\begin{equation}
 \E\tau+\PP(\tau<\zeta)=O(h^{b_0})\qquad(b_0\le s)\,. \label{eq:alive}
\end{equation}
For $b_0>s$, shrink the ball and $L$ so a fixed $p\in(s,b_0)$ satisfies $\delta(v,\sqrt h)<2-2p$ with a uniform gap. The same argument with $h^p$, using just the nonpositive jump term, gives $O(h^p)$ in~\eqref{eq:alive}. The constants here can depend on the neighbourhood.

\begin{proof}[Proof of Theorem~\ref{thm:local-order}]
If $b_0>s$, use $f=h^s$. If $b_0=s$, use the divided difference in~\eqref{eq:divided} and take $b_-$ so close to $s$ that $b_->s-1/2$. In the two cases, respectively,~\eqref{eq:frozenpower} gives
\begin{equation*}
 -\loc_0 f=K(v)h^{-q},\qquad
 K(v)=2s\sigma(v,0)^2
 \begin{cases}
   \nu_0(v)-s,& b_0>s,\\
   1,& b_0=s\,.
 \end{cases}
\end{equation*}
In the second case the variable harmonic power cancels the denominator, including at equality by continuity. The error in~\eqref{eq:powererror} is $o(h^{-q})$ uniformly on the ball. By~\eqref{eq:rate}, $(-\Ak f)/\lambda$ is consequently as close as desired to $K(v_0)/\Lambda(v_0)>0$ throughout a sufficiently small neighbourhood. Fix it first. The stopped identity is
\begin{equation*}
 f(h,v_0)-\E[f(H_\tau,V_\tau)\ind_{\{\tau<\zeta\}}]
       =\E\int_0^\tau(-\Ak f)(H_t,V_t)\dd t\,.
\end{equation*}
Here $f$ is bounded on the stopped range, tends to zero uniformly at contact, and the integrand is nonnegative. By~\eqref{eq:alive} and its $b_0>s$ counterpart the terminal expectation and the probability of a later terminal jump are $o(f(h,v_0))$. Since $\ind_{\{0<t\le\tau\}}$ is predictable, compensation gives
\begin{equation*}
 0\le J(h,v_0)-\E\int_0^\tau\lambda(H_t,V_t)\dd t
   =\PP_{h,v_0}(\J,\,\tau<\zeta)\le\PP_{h,v_0}(\tau<\zeta)\,.
\end{equation*}
Comparing the two integrals and then shrinking the neighbourhood proves both equivalents.

Suppose $0<b_0<s$. Take $b_+<s$ and choose $r$ in~\eqref{eq:rchoice} with $r<s$. The bound for $g$ then controls $h^{-q}$ as well. Compensation and~\eqref{eq:alive} yield the upper bound $J(h,v_0)\le C h^{b_0}$. A lower bound requires a test that remains valid after a tangential exit. Take $0\le\chi\le1$ smooth with compact support in $B_0$ and $\chi(v_0)=1$. Put
\begin{equation*}
 f(h,v)=\chi(v)\bigl(h^{b_*(v)}+h^r\bigr)\xi(h)
\end{equation*}
with a nonnegative smooth cutoff $\xi$ equal to one near zero and zero above $L$. We claim $\Ak f\ge-C\lambda$ globally. In $B_0$ at small heights the actual continuous normal part on $h^{b_*}+h^r$ is nonnegative. Indeed the error $O(h^{b_--1/2})$ is dominated by the positive term of order $h^{r-1}$, and multiplication by $\chi$ preserves its sign. The remaining tangential and jump terms are $O(h^{b_--q}\ell_h^3)$ by the proof of Lemma~\ref{lem:var}. On the intervening compact height range the generator is bounded for $v\in\overline B_0$ and $\lambda$ is bounded below. Outside the support an initially zero nonnegative test has nonnegative generator. This proves the claim. At bounded localization times $T_n$ increasing to $\zeta$, the claim gives
\begin{equation*}
 f(h,v_0)\le\E f(H_{T_n},V_{T_n})+C\E\int_0^{T_n}\lambda(H_t,V_t)\dd t\,.
\end{equation*}
Since $\zeta<\infty$, boundedness of $f$ and its zero terminal limit give
\begin{equation*}
 h^{b_0}\le f(h,v_0)\le C\E\int_0^\zeta\lambda(H_t,V_t)\dd t=CJ(h,v_0)
\end{equation*}
for small $h$, completing the proof.
\end{proof}

\subsection{Flattening a graph}
For a family $\phi_\kappa=\kappa\phi$, keep the coefficients, mark law and initial height fixed as $\kappa$ varies. The normal loss is multiplied by $\kappa$ at each fixed state. The density and rate bounds in~\eqref{eq:kernel} acquire the common factor $\kappa^q$. The constants in the local estimates above depend on the neighbourhood and need not be uniform in this limit. A global comparison gives the following joint estimate.

\begin{theorem}\label{thm:flat}
Suppose $\delta\equiv d<2$, put $b_0=1-d/2$, $L=\kappa^{-q/s}$ and $x=h/L$. Uniformly over $\kappa>0$, $v\in\R^m$ and $0<x\le1/2$,
\begin{equation}
 J_\kappa(h,v)\asymp
 \begin{cases}
 x^s,& b_0>s,\\
 x^s(1+\log(1/x)),& b_0=s,\\
 x^{b_0},& b_0<s\,.
 \end{cases} \label{eq:flat}
\end{equation}
For a fixed $h>0$, the jump probability therefore has order $\kappa^q$, $\kappa^q\log(1/\kappa)$ or $\kappa^{q b_0/s}$, respectively, as $\kappa\downarrow0$.
\end{theorem}
\begin{proof}
For $0<x\le1$ choose
\begin{equation*}
 f(x)=
 \begin{cases}
 x^s,& b_0>s,\\
 x^s(\log(1/x)+1/s),& b_0=s,\\
 x^{b_0}-(b_0/s)x^s,& b_0<s\,.
 \end{cases}
\end{equation*}
Each is increasing with $f(0)=0$ and satisfies $d f'+2xf''=-k x^{-q}$ with $k=2s(b_0-s),\,2s,\,2b_0(s-b_0)$, respectively. For $h<L$ the killed generator on $f(h/L)$ is at most $-k\sigma_-^2 x^{-q}/L$ since all losses decrease $f$. Here $\lambda_\kappa\le\Lambda_+ x^{-q}/L$ by $\kappa^q L^s=1$. Stopping at $L$ or death, the upper passage probability is at most $f(x)/f(1)$ and the probability of a fatal mark before passage at most $\Lambda_+ f(x)/(k\sigma_-^2)$. This proves the upper bound.

For the lower bound take a smooth cutoff $0\le\chi\le1$ equal to one on $[0,1/2]$ and zero near and above one. Put $g(x)=\int_0^{x\wedge1}\chi(u)f'(u)\dd u$. Then $g$ is bounded, nondecreasing, and agrees with $f$ on $[0,1/2]$. Both $\sup xg'(x)$ and $\sup x^q|dg'+2xg''|$ are finite. Consequently
\begin{equation*}
 0\le g(x)-g(x(1-u))\le \bigl(\sup_{t>0}tg'(t)\bigr)|\log(1-u)|\qquad(0<u<1)\,.
\end{equation*}
Using~\eqref{eq:lograte} for the scaled graph and bounding the fatal contribution by $\|g\|_\infty\lambda_\kappa$, we obtain $\mathcal A^\dagger_\kappa g(h/L)\ge-Cx^{-q}/L\ge-C'\lambda_\kappa$. The constants are independent of $\kappa,h,v$. The bounded test vanishes at death, so stopping as in Theorem~\ref{thm:local-order} yields $g(x)\le C' J_\kappa(h,v)$.
\end{proof}

At $\kappa=0$ the normal equation has no losses. When $d_+<2$, the upper-exit argument of Corollary~\ref{cor:censor} gives finite continuous contact almost surely. For $d_-\ge2$, the normal generator on $\log(L/h)$ is $\sigma^2(2-\delta)/h\le0$. Stopping between $\varepsilon$ and $L$ and letting $\varepsilon\downarrow0$ excludes contact before $L$, and then~\eqref{eq:nonexplosion} gives infinite lifetime. Thus in this last regime the branch persists for a flat graph, whereas every $\kappa>0$ leads to jump exit almost surely.

\section{Explicit bounds for the terminal mark}\label{sec:powers}
The preceding results give asymptotic orders. For finite heights it is useful to have constants that can be evaluated directly. We first bound jump exit before an upper crossing and then estimate the chance that a fatal mark arrives near the fold. These probabilities differ because a path can return to the fold many times.

\subsection{A bound uniform in the tangential state}
Suppose $d_+<2$ and choose $p$ as in~\eqref{eq:p} with $d_*=d_+$. Stopping $h^p$ at height $L>h$ as in Lemma~\ref{lem:local}, with no tangential restriction, gives
\begin{equation*}
 J(h,v)\le h^p\left(L^{-p}+\frac{\Lambda_+}{a_p}L^{s-p}\right).
\end{equation*}
The terms bound, respectively, the probability of reaching $L$ and that of a fatal jump before the upper passage. Differentiating gives
\begin{equation}
 L_*=\left(\frac{a_p p}{\Lambda_+(s-p)}\right)^{1/s},\qquad
 J(h,v)\le 1\wedge\frac{s}{s-p}\left(\frac h{L_*}\right)^p\,.
 \label{eq:optimized}
\end{equation}
Whenever the second bound is below one, $L_*>h$ as required. For $\phi_\kappa=\kappa\phi$, replacing $\Lambda_+$ by $\kappa^q\Lambda_+$ yields $J_\kappa=O(h^p\kappa^{qp/s})$ even with variable $\delta$ uniformly below two.

\subsection{Powers for a quadratic graph}
Let $\phi(v)=v^\top K v$ with a positive definite symmetric matrix $K$. In this case
\begin{equation}
 \pi_{h,v}(w)=C(h,v)w^{-1-q},\quad
 C(h,v)=\tfrac12\int_{\sph}(\theta^\top A^\top K A\theta)^q\,\mu(\dd\theta)\,,
 \quad \lambda=\frac{C(h,v)}q h^{-q}\,. \label{eq:quad}
\end{equation}
Indeed $D=z^\top A^\top KAz$, so the radial substitution of Proposition~\ref{prop:rate} is exact. Write $0<C_-\le C(h,v)\le C_+$ for uniform bounds. For $m=1$, $\phi(v)=\kappa v^2$, $A=a>0$ and $\nu(\dd z)=c|z|^{-1-\alpha}\dd z$, these are $C_\pm=c\kappa^q a_\pm^{2q}$. In~\eqref{eq:optimized} one may then take $\Lambda_+=C_+/q$.

\begin{lemma}\label{lem:mellin}
For $p>q-1$ define
\begin{equation*}
 m_q(p)=\frac{\Gamma(1-q)\Gamma(1+p)}{q\Gamma(1+p-q)}\,.
\end{equation*}
In the quadratic model, with zero value at the cemetery,
\begin{align}
 \Ak h^p&=\sigma^2p(\delta+2p-2)h^{p-1}-C(h,v)m_q(p)h^{p-q}, \label{eq:mellin}\\
 \Ac h^p&=\sigma^2p(\delta+2p-2)h^{p-1}-C(h,v)[m_q(p)-1/q]h^{p-q}\,.\notag
\end{align}
\end{lemma}
\begin{proof}
Substitution $w=hu$ reduces the coefficient of the relative loss to
\begin{equation}
 \frac1q+\int_0^1[1-(1-u)^p]u^{-1-q}\dd u=m_q(p)\,. \label{eq:beta}
\end{equation}
For $p>0$, integration by parts gives $(p/q)\int_0^1 u^{-q}(1-u)^{p-1}\dd u$. Both sides of~\eqref{eq:beta} are holomorphic for $\operatorname{Re}p>-1$, interpreting the reciprocal gamma function by its entire extension. On compact subsets the numerator is $O(u)$ at zero and the singularity at one is integrable, also after logarithmic differentiation. Analytic continuation gives the identity, and $p>q-1$ ensures positivity. Removing the tail integral $1/q$ gives the censored formula.
\end{proof}

\begin{proposition}[Occupation and preterminal height]\label{prop:occ}
Use either the positive $p$ of~\eqref{eq:p} with $d_*=d_+<2$ or, when $d_->2$, put
\begin{equation*}
 p=-\theta,\qquad 0<\theta<\min((d_--2)/2,s),\qquad
 a_p=\sigma_-^2\theta(d_--2-2\theta)\,.
\end{equation*}
Then
\begin{align}
 a_p\E\int_0^\zeta H_t^{p-1}\dd t
       +C_-m_q(p)\E\int_0^\zeta H_t^{p-q}\dd t&\le h_0^p,\label{eq:occ}\\
 \E\int_0^\zeta\ind_{\{Y_t\le\varepsilon\}}\dd t
       &\le h_0^p\varepsilon^{2(1-p)}/a_p,\notag\\
 \PP(\J,\,Y_{\zeta-}\le\varepsilon)
       &\le \frac{C_+ h_0^p}{q a_p}\varepsilon^{2(s-p)}\,.\label{eq:near}
\end{align}
For negative $p$ the probability of ever entering $0<H\le\varepsilon^2$ alive is at most $(\varepsilon^2/h_0)^\theta$ when $\varepsilon^2<h_0$.
\end{proposition}
\begin{proof}
In both ranges the continuous term in~\eqref{eq:mellin} is at most $-a_p h^{p-1}$. Applying~\eqref{eq:dynkin} gives~\eqref{eq:occ}. On $H\le\varepsilon^2$ one has $1\le\varepsilon^{2(1-p)}H^{p-1}$ and $H^{-q}\le\varepsilon^{2(s-p)}H^{p-1}$. Integrating the first inequality and compensating terminal marks with the second proves the next two estimates. For $p=-\theta$ stop also at the first alive lower entry and retain the value at least $\varepsilon^{-2\theta}$ there.
\end{proof}

When $d_-\ge2$ the same calculation gives an explicit height barrier. Differentiating~\eqref{eq:beta} at zero gives $A_q=[\psi(1)-\psi(1-q)]/q$, where $\psi=\Gamma'/\Gamma$. Put $D_q=m_q(s)-1/q>0$. If $C_+D_q L^s\le\sigma_-^2s^2$, then on $0<h\le L$,
\begin{equation*}
 \Ac(-\log h)\le C_+A_q h^{-q},\qquad
 \Ac h^s\ge \sigma_-^2 s^2h^{-q}\,.
\end{equation*}
Thus $\log(L/h)+C_+A_q(L^s-h^s)/(\sigma_-^2s^2)$ is nonnegative with nonpositive censored generator. The correction compensates for the accepted losses when the continuous logarithmic drift vanishes.

\section{Finite-time calculations}\label{sec:computations}
We specialize to one tangential coordinate and $\phi(v)=\kappa v^2$. The coefficients are
\begin{equation}
 \begin{gathered}
 \alpha=1.2,\quad c=0.12,\qquad b(v)=-v,\quad\eta=0.4,\\
 \sigma(v)=1+0.15\tanh v,\qquad a(v)=1+0.10\tanh v,\qquad
 \delta(v)=\delta_0+0.20\tanh v\,.
 \end{gathered}\label{eq:family}
\end{equation}
At $\delta_0=1.2$, the point $v=0$ lies exactly at the logarithmic transition of Theorem~\ref{thm:local-order}. At $\delta_0=2.2$ the infimum of $\delta$ is two, approached as $v\to-\infty$. At $\delta_0=3$ the dimension stays uniformly above two. In all three cases an accepted mark changes the future normal coefficients through its update of $V$.

\subsection{Analytical bounds}
For $\delta_0=1.2$ we have $d_+=1.4$ and may take $p=0.2$ in~\eqref{eq:optimized}. At $h_0=10^{-4}$ the jump bound increases from $0.22178$ to $0.88294$ as $\kappa$ increases from $0.01$ to $1$. At $h_0=10^{-8}$ the corresponding values are $0.03515$ and $0.13994$. These are infinite-horizon bounds. Figure~\ref{fig:bounds} compares the effect of curvature on jump exit with that of a restriction on the pre-jump radius. The latter gives $F_{\mathrm{near}}(\varepsilon)=\PP(\J,Y_{\zeta-}\le\varepsilon)$, where $Y_{\zeta-}\le\varepsilon$ means $H_{\zeta-}\le\varepsilon^2$.

\begin{figure}[htbp]
\centering
\definecolor{curveblue}{HTML}{145486}
\definecolor{curvered}{HTML}{A83818}
\definecolor{curvegreen}{HTML}{006752}
\tikzset{
  first curve/.style={draw=curveblue,line width=1.1pt},
  second curve/.style={draw=curvered,line width=1.1pt,dash pattern=on 5pt off 2pt},
  third curve/.style={draw=curvegreen,line width=1.1pt,dash pattern=on 5pt off 2pt on 1pt off 2pt},
  curve label/.style={pos=.42,sloped,above=1.3pt,text=black,fill=white,inner sep=1pt,font=\small},
  guide/.style={black!19,line width=.35pt},
  axis/.style={black!75,line width=.55pt},
  tick/.style={font=\footnotesize,inner sep=1pt}
}
\begin{tikzpicture}[x=43pt,y=63pt]
 \foreach \x in {-4,...,0}{
   \draw[guide] (\x,-1.8) -- (\x,.11);
   \draw[axis] (\x,-1.8) -- ++(0,-2.5pt) node[tick,below=2pt] {$10^{\x}$};
 }
 \foreach \y in {-1,0}{
   \draw[guide] (-4,\y) -- (0,\y);
   \draw[axis] (-4,\y) -- ++(-2.5pt,0) node[tick,left=2pt] {$10^{\y}$};
 }
 \draw[axis] (-4,.11) -- (-4,-1.8) -- (0,-1.8);
 \node[rotate=90] at ([xshift=-35pt]-4,-.845) {Bound on $\PP(\J)$};
 \node at ([yshift=-30pt]-2,-1.8) {Curvature coefficient $\kappa$};
\draw[first curve] (-4,-0.8540683168) -- node[curve label] {$h_0=10^{-2}$} (-1.1531056107,0) -- (0,0);
\draw[second curve] (-4,-1.2540683168) -- node[curve label] {$h_0=10^{-4}$} (0,-0.0540683168);
\draw[third curve] (-4,-1.6540683168) -- node[curve label] {$h_0=10^{-6}$} (0,-0.4540683168);
\end{tikzpicture}\hfill
\begin{tikzpicture}[x=43pt,y=24.556pt]
 \foreach \x in {-5,...,-1}{
   \draw[guide] (\x,-4.75) -- (\x,.15);
   \draw[axis] (\x,-4.75) -- ++(0,-2.5pt) node[tick,below=2pt] {$10^{\x}$};
 }
 \foreach \y in {-4,...,0}{
   \draw[guide] (-5,\y) -- (-1,\y);
   \draw[axis] (-5,\y) -- ++(-2.5pt,0) node[tick,left=2pt] {$10^{\y}$};
 }
 \draw[axis] (-5,.15) -- (-5,-4.75) -- (-1,-4.75);
 \node[rotate=90] at ([xshift=-35pt]-5,-2.3) {Bound on $F_{\mathrm{near}}(\varepsilon)$};
 \node at ([yshift=-30pt]-3,-4.75) {Radius threshold $\varepsilon$};
\draw[first curve] (-5,-1.7316386188) -- node[curve label] {$\delta_0=1.2,\ p=0.2$} (-1,-0.1316386188);
\draw[second curve] (-5,-4.5174208792) -- node[curve label] {$\delta_0=3,\ p=-0.1$} (-1,-0.5174208792);
\end{tikzpicture}
\caption{Upper bounds on jump exit. The left panel shows~\eqref{eq:optimized} at $\delta_0=1.2$ and $p=0.2$. The slope is $0.3$ until the bound reaches one. The right panel shows~\eqref{eq:near} at $h_0=0.05$ and $\kappa=0.25$. The slopes are $0.4$ and $1$ for $\delta_0=1.2$ and $\delta_0=3$, respectively.}
\label{fig:bounds}
\end{figure}

\subsection{Sampling the branch between proposals}
Retain marks with $|z|\ge\varrho$ at rate $2c\varrho^{-\alpha}/\alpha$, using independent exponential waiting times. The sign is fair and the conditional magnitude has tail $(\varrho/r)^\alpha$ for $r\ge\varrho$. From each partition point $t_j$, take $t_{j+1}$ to be the earlier of $t_j+\Delta$ and the next retained arrival, stopping also at the observation horizon if prescribed. This gives a partition by stopping times. Between arrivals evolve $V$ by its exact Ornstein--Uhlenbeck transition. On a step of length $t$, freeze $d=\delta(v)$ and $\sigma_*=\sigma(v)$ at the left endpoint. For starting height $h$, the nonnegative squared Bessel transition gives the proposed height
\begin{equation*}
 h'=\sigma_*^2 t\,\chi'^2_d\left(h/(\sigma_*^2t)\right)
\end{equation*}
in terms of a noncentral chi-square variable~\cite[Chap.~XI]{RevuzYor1999}. A positive endpoint alone does not determine survival within the step.

\begin{lemma}[Survival between endpoints]\label{lem:bridge}
For $1\le d<2$ the conditional probability of no contact between these positive endpoints is
\begin{equation}
 \frac{I_{1-d/2}(z)}{I_{d/2-1}(z)},\qquad z=\frac{\sqrt{hh'}}{\sigma_*^2t}\,,
 \label{eq:bridge}
\end{equation}
where $I_\nu$ denotes the modified Bessel function. For $d\ge2$ this probability is one.
\end{lemma}
\begin{proof}
Scale time by $\sigma_*^2$ and put $\nu=d/2-1$. For $\nu>-1$ and radii $x=\sqrt h$, $y=\sqrt{h'}$, the nonnegative Bessel transition density at time $u$ is
\begin{equation*}
 p^\nu(u,x,y)=\frac yu (y/x)^\nu e^{-(x^2+y^2)/(2u)}I_\nu(xy/u)
\end{equation*}
by the noncentral chi-square density. For $\nu<0$ the function $x^{2\nu}$ is harmonic for $L_{-\nu}$, where $L_b=\tfrac12\partial_{xx}+(2b+1)\partial_x/(2x)$. Direct differentiation gives $x^{-2\nu}L_{-\nu}(x^{2\nu}f)=L_\nu f$. On compact subintervals of $(0,\infty)$ the stopped density change by this harmonic function is bounded. Uniqueness of the stopped diffusion and exhaustion therefore give the density killed at zero as $(y/x)^{2\nu}p^{-\nu}(u,x,y)$, since index $-\nu>0$ cannot reach zero. This is the Bessel change of index~\cite[Sec.~2]{Serafin2017}. Its ratio to $p^\nu$ gives~\eqref{eq:bridge}. Nonattainment for $d\ge2$ follows from the logarithmic height test of Section~\ref{sec:small}.
\end{proof}

An independent uniform draw implements~\eqref{eq:bridge}. The calculation uses scaled Bessel functions and the connection formula~\cite[Eq.~10.27.2]{NISTDLMF}. If contact occurs, the step endpoints bracket its time. Otherwise, at a retained arrival the updated pre-jump value $V_-$ determines $a(V_-)$. The proposal subtracts $\kappa a(V_-)^2 z^2$ from $H$ and, on acceptance, adds $a(V_-)z$ to $V$. The procedure samples surviving endpoints and the cause of termination, recording a bracketing interval for any continuous contact.

\subsection{Convergence of the terminal causes}
Accuracy of state variables away from zero does not by itself justify estimates of the cause of death. A surviving approximation close to zero could return to the interior. The power bound gives uniform control of that possibility.

\begin{proposition}\label{prop:approx}
For the family~\eqref{eq:family} with $\delta_0\in\{1.2,2.2,3\}$, the lifetime and jump-exit indicator of the truncated process with frozen normal coefficients converge jointly in law to $(\zeta,\ind_{\J})$ as $\varrho,\Delta\downarrow0$, with no restriction on their relative rates. Recording the right endpoint of a contact interval gives the same limit.
\end{proposition}
\begin{proof}
First, the approximate lifetime is finite almost surely for any fixed cutoff and step. The probability of an alive upper passage to $M$ by time $T$ satisfies~\eqref{eq:nonexplosion}, by the same height estimate. Without such a passage, survival requires no mark of size at least $r_M=\max(\varrho,\sqrt{M/(\kappa a_-^2)})$. Its probability is bounded by $\exp(-2cT r_M^{-\alpha}/\alpha)$. Taking $M=T^p$ with $1<p<1/q$ makes both bounds tend to zero.

Couple the processes by using the same $B,W,N$ and solving the frozen square-root equation continuously between partition points up to first contact. By Lemma~\ref{lem:bridge} its surviving endpoints and contact indicators on this grid have the law used by the sampler. On any compact subset of $h>0$ the approximating and exact states converge to each other uniformly in probability up to the first exit of either, including the proposed exit increment. The dependence of the partition on the marks enters the following estimate.

First suppress marks above $R>1$ on a fixed time interval $[0,T]$. The probability of any such proposal tends to zero as $R\to\infty$. Extend the state coefficients smoothly and boundedly from a slightly larger compact set, with bounded first derivatives. In the normal integral use compensated losses and their drift for $|z|\le R$. On this range the tangential and normal jump coefficients have Lipschitz bounds $C|z|$ and $C|z|^2$, respectively, both square integrable. The compensator of the tangential marks on every symmetric annulus is zero. If $e(t)$ is the expected squared supremum of the difference of the two extended states up to $t$, the martingale maximal inequality and Cauchy--Schwarz for the drifts give
\begin{equation}
 e(t)\le C_{R,T}\left(\int_0^t e(u)\dd u+\varrho^{2-\alpha}
   +\E\int_0^t |\widehat V_{u-}-\widehat V_{\pi(u)}|^2\dd u\right).
 \label{eq:strong}
\end{equation}
Here $\widehat V$ is the approximation and $\pi(u)$ is the last partition point strictly before $u$. In fact the omitted squared martingale integrands integrate to $O(\varrho^{2-\alpha}+\varrho^{4-\alpha})$ and the omitted normal drift is $O(\varrho^{2-\alpha})$. All common jumps use current pre-jump states. Only the normal continuous coefficients use a lagged tangential value. Between successive points $\widehat V$ has bounded drift and diffusion after extension and no retained jump in the open interval. Conditional on the retained proposal schedule, the Brownian increments are unchanged, so the last integral is $O_T(\Delta)$. Gronwall's inequality gives the claimed convergence, first for the extended equations and then until exit. At a crossing we compare the proposed states before sending either path to the cemetery.

On $\J$ the height just before death is positive and the proposed terminal height is strictly negative almost surely, by the density in~\eqref{eq:kernel} and compensation. The path before that mark is contained in some interior compact set. On restricting the time, state bounds, mark size and strict margins by deterministic cutoffs, the preceding coupling gives the same fatal mark for the approximation with probability tending to one. Removing these restrictions exhausts $\J$. On every compact time interval strictly before death the same argument excludes premature termination with probability tending to one.

It remains to treat $\Ct$ when $\delta_0=1.2$. Fix $0<p<\min(1-d_+/2,s)$ and a height $L>0$. From any stopping time with approximating height $x<L$, the conditional probability of failure to make continuous contact within a further time $u>0$ is at most
\begin{equation}
 (x/L)^p+\frac{x^p}{a_p}\left(\Lambda_+L^{s-p}+\frac{L^{1-p}}u\right).
 \label{eq:delay}
\end{equation}
Indeed, the stopped estimate on $h^p$ holds with every predictable frozen dimension and variance in the same bounds. The retained loss is nonnegative and the fatal intensity is at most the full intensity. Bound upper passage and fatal exit as in~\eqref{eq:local-rate}, and use Markov's inequality for the remaining time. This argument applies also in the middle of a step.

Let $\tau_a$ be the first alive entry of the true height into $(0,a]$, with $0<a<h_0$ and value $\infty$ if there is no entry. On $\Ct$ these times increase to $\zeta$ as $a\downarrow0$, and $H_{\tau_a}>0$. For fixed $a$, localization up to $\tau_a$ gives survival of the approximation to $\tau_a$ with height at most $2a$, except on a subset of $\Ct$ of probability tending to zero. Indeed one can first restrict to $\tau_a\le T$, bounded states and $H_{\tau_a}$ bounded below by a positive margin, and then remove these cutoffs. Apply~\eqref{eq:delay} on the event of an alive approximating height at most $2a$ at $\tau_a$, without conditioning on the future event $\Ct$. Letting $a\downarrow0$ gives the same cause and a time difference tending to zero in probability on $\Ct$. The two causes exhaust the law. Rounding a contact time changes it by at most $\Delta$.
\end{proof}

\begin{corollary}\label{cor:atom}
For the family in Proposition~\ref{prop:approx}, the lifetime distribution has no atoms. The two cause probabilities up to time $T$ and the survival probability at $T$ converge for every fixed $T>0$.
\end{corollary}
\begin{proof}
The time distribution of jump exit is absolutely continuous by~\eqref{eq:jump}. To exclude an atom of continuous contact at $t>0$, fix $0<r<t$. In~\eqref{eq:family} the tangential equation is autonomous and can be continued after death. Condition on $B,N$ and on $W$ up to $t-r$. The future increments of $W$ remain Brownian and the path of $V$ is fixed. On survival to $t-r$, start $X$ at $H_{t-r}$ with the same continuous normal coefficients and Brownian motion but no jumps, using the nonnegative continuation at zero. The time change by $\int_{t-r}^\cdot\sigma^2\dd u$ gives a square-root equation with deterministic dimension at least one. Comparison with squared Bessel motion of dimension one started at zero gives, conditionally,
\begin{equation*}
 \PP(X_t\le\epsilon r\mid B,N,W|_{[0,t-r]})\le C\sqrt\epsilon\,,
\end{equation*}
since the latter motion is a squared Brownian motion at clock time at least $\sigma_-^2 r$.

Up to $\tau=t\wedge\zeta$ we have $X\ge H$, including the proposed value at a fatal mark. Both comparisons follow by smoothing the positive part of the smaller process minus the larger one. Use smooth convex approximations with second derivatives supported in $(a_n,a_{n-1})$ of mass one and bounded by $2/(nu)$ at $u>0$, where $a_n=e^{-n(n+1)/2}$. Integrate twice from zero, extending by zero to the left. The drift difference is nonpositive, downward losses decrease the test, and $(\sqrt x-\sqrt y)^2\le|x-y|$ bounds the expected diffusion correction by $C r/n$. Localization and passage to the limit give the comparisons.

The difference $X-H$ up to $\tau$ is a local martingale plus the accumulated losses. Conditional localization and Fatou's lemma bound its conditional mean at $\tau$ by
\begin{equation*}
 S_r=\kappa a_+^2\int_{(t-r,t]}\int z^2 N(\dd u,\dd z)\,,
\end{equation*}
which is finite for each fixed mark path outside a null set. On continuous contact at $t$ the difference equals $X_t$. Therefore
\begin{align*}
 \PP(\Ct,\zeta=t)&\le C\sqrt\epsilon+\E[1\wedge(S_r/(\epsilon r))]\\
 &\le C\sqrt\epsilon+
 r\int \left(1\wedge\frac{\kappa a_+^2 z^2}{\epsilon r}\right)\nu(\dd z)
 \le C\sqrt\epsilon+C'\epsilon^{-q}r^{1-q}\,.
\end{align*}
Let $r\downarrow0$ and then $\epsilon\downarrow0$. The convergence now follows from Proposition~\ref{prop:approx}.
\end{proof}

\subsection{Finite-horizon probabilities}
Table~\ref{tab:sim} reports estimates for $20\,000$ paths per row, starting at $(h_0,v_0)=(0.05,0)$ and stopped at $T=1$. The rows use distinct seeds. For $\delta_0=1.2$, $\varrho=0.02$ and $\Delta=1/256$, the estimated probabilities of jump exit are $0.04950$, $0.10700$ and $0.21525$ as $\kappa$ increases from $0.0625$ to $0.25$ and $1$. The corresponding sampling standard errors are $0.00153$, $0.00219$ and $0.00291$. For the two larger values of $\delta_0$ every frozen interval has dimension at least two, so continuous contact has probability zero already at finite resolution.

\begin{table}[htbp]
\centering\small
\caption{Estimated probabilities of continuous contact by time one, jump exit by time one and survival beyond time one. The mark cutoff is $\varrho$ and the maximum time step is $\Delta$.}
\label{tab:sim}
\smallskip
\begin{tabular}{rrrrrrr}
\toprule
$\delta_0$ & $\kappa$ & $\varrho$ & $\Delta$ & Contact & Jump & Survival\\
\midrule
1.2 & 0.25 & 0.08 & 1/128 & 0.69685 & 0.09860 & 0.20455 \\
1.2 & 0.25 & 0.04 & 1/128 & 0.69185 & 0.10195 & 0.20620 \\
1.2 & 0.25 & 0.04 & 1/256 & 0.69605 & 0.10395 & 0.20000 \\
1.2 & 0.25 & 0.02 & 1/256 & 0.68910 & 0.10700 & 0.20390 \\
2.2 & 0.25 & 0.04 & 1/256 & 0.00000 & 0.18135 & 0.81865 \\
3 & 0.25 & 0.08 & 1/128 & 0.00000 & 0.13450 & 0.86550 \\
3 & 0.25 & 0.04 & 1/256 & 0.00000 & 0.13060 & 0.86940 \\
3 & 0.25 & 0.02 & 1/256 & 0.00000 & 0.12520 & 0.87480 \\
1.2 & 0.0625 & 0.02 & 1/256 & 0.71500 & 0.04950 & 0.23550 \\
1.2 & 1 & 0.02 & 1/256 & 0.63795 & 0.21525 & 0.14680 \\
\bottomrule
\end{tabular}
\end{table}

The standard errors measure sampling variation at the indicated resolution. The omitted tangential quadratic variation and the omitted mean normal loss have respective rates
\begin{equation*}
 \frac{2ca(v)^2}{2-\alpha}\varrho^{2-\alpha},\qquad
 \frac{2c\kappa a(v)^2}{2-\alpha}\varrho^{2-\alpha}\,.
\end{equation*}
These rates describe the driving terms. Corollary~\ref{cor:atom} gives convergence at $T=1$. The bias at a fixed resolution is separate from the sampling error.

The files \path{anc/paths_1.csv} through \path{anc/paths_5.csv} each contain two consecutive cases in table order, with one record per path. Running \texttt{python anc/reproduce.py} from the source directory computes the entries and their standard errors from these records, evaluates the analytical bounds and generates the five curves in Figure~\ref{fig:bounds} as TikZ paths. Use \verb|--simulate| to regenerate all paths from the listed seeds. The script includes the parameter values, column definitions and software versions.

\section*{Acknowledgement}
ChatGPT assisted with proofreading, language editing, and the development and checking of mathematical arguments.

\begingroup
\renewcommand*{\bibfont}{\small}
\raggedright
\printbibliography
\endgroup
\end{document}